\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
  letterpaper,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
\usepackage[bidi=basic]{babel}
\else
\usepackage[bidi=default]{babel}
\fi
\babelprovide[main,import]{english}

\def\languageshorthands#1{}
\usepackage{amssymb,amsmath}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Curvature Ambiguity in Two-Mass Scattering at Matched Momentum},
  pdflang={en},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Curvature Ambiguity in Two-Mass Scattering at Matched Momentum}

\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\
\small\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\
\small\href{https://orcid.org/0009-0004-1291-515X}{ORCID 0009-0004-1291-515X}}
\hypersetup{pdfauthor={Lin Tao}}

\date{}

\begin{document}
\maketitle
\begin{abstract}
We study the recovery of a linearized scalar-curvature average from two complex far-field coefficients at matched momentum, one for each scalar mass, at a single nonforward angular pair. A known static conformal profile has unknown amplitude bounded by A. Both masses experience the same unknown real potential within each candidate geometry, with its integral and pointwise norms bounded by B. Subtraction cancels the potential at first order. The common response and the mixed term together have real rank four, even at backscatter. We construct distinct geometries with identical nonlinear records. When the profile has nonzero Fourier coefficient at the momentum transfer, we determine the sharp leading coefficient of the deterministic minimax error as A and B shrink independently, for noise up to order AB including zero.
\end{abstract}
\noindent\textbf{Keywords.} inverse scattering, scalar curvature, conformal metrics, minimax estimation, Klein--Gordon equation

\section{Laboratory convention and
target}\label{laboratory-convention-and-target}

Use signature \((-,+,+,+)\), \(\Box_\eta=-\partial_t^2+\Delta\), and
units with \(c_{\mathrm{light}}=\hbar=1\). A single exterior clock,
spatial origin, axes, length unit and phase reference fix the chart in
both worlds and both channels. Use numerical values in these fixed units
throughout. The potential has the physical dimensions of mass squared.
The caps below refer to the same chart before any field redefinition.

Take \(g=\Omega^2\eta\), \(\Omega=1+af(x)>0\), with a fixed real
\(f\in C_c^\infty(\mathbb R^3)\) and \(f\ne0\). The case \(f=0\) gives a
constant zero target. Order the masses so that \(\mu_j=m_j^2\) and
\(0\le\mu_1<\mu_2\). Write \(d=\mu_2-\mu_1\).

Fix \(k>0\) and unit vectors \(\theta\ne\theta'\) before reading data.
Put

\[
p=k\theta,\qquad t_*=-k\theta',\qquad q=p+t_*,\qquad
\omega_j=\sqrt{k^2+\mu_j}.
\]

Here \(t_*\) is a spatial vector. Backscattering is allowed. There is no
second pair in the protocol. The proof applies separately to any
predeclared replacement pair.

\textbf{Gauge and rulers.} The exterior reference is exactly Minkowski.
Inside, the conformal Cartesian ansatz and the prescribed laboratory
labels fix how the two worlds are compared. A passive change of chart
transports the reference, spatial labels, test density and fields
together. An active, state-dependent relabelling of the profile or
dilation of one mass standard would change the experiment. We do not
quotient by conformal changes of the physical metric. The transformation
of the wave field below is an identity outside the support.

\textbf{Frozen curvature measurement.} Use the curvature convention
\(R^\rho{}_{\sigma\mu\nu}=\partial_\mu\Gamma^\rho_{\nu\sigma}-\partial_\nu\Gamma^\rho_{\mu\sigma}+\cdots\)
and \(R_{\sigma\nu}=R^\rho{}_{\sigma\rho\nu}\). Choose once a real
\(\chi\in C_c^\infty(\mathbb R)\) of integral one and set
\(w_0=f/\int f^2\,dx\). Define the linearized scalar-curvature smear
using the flat reference density,

\[
\begin{aligned}
R_g&=-6\Omega^{-3}\Delta\Omega,\\
R^{(1)}_\eta[h]&=\partial_\mu\partial_\nu h^{\mu\nu}
                     -\Box_\eta\operatorname{tr}_\eta h,\\
R^{(1)}_\eta[2af\eta]&=-6a\Delta f,\\
\mathcal K(a)&=\int\chi(t)w_0(x)R^{(1)}_\eta[2af\eta]\,dt\,dx
           =\kappa a,\qquad
\kappa=6\frac{\int|\nabla f|^2\,dx}{\int f^2\,dx}>0 .
\end{aligned}
\tag{1}
\]

This tests the Ricci scalar. The Weyl tensor vanishes in this class. The
exact formula follows by inserting \(\log\Omega\) into
\(-6\Omega^{-2}(\Box_\eta\log\Omega+|\nabla\log\Omega|^2)\) for static
\(\Omega\). A pure infinitesimal diffeomorphism contributes
\(\mathcal L_X R_\eta=0\) to the linearization. Equation (1) fixes the
target for the entire comparison.

As a check on physical distinctness, the same fixed test density applied
to the exact \(R_g\) has derivative \(\kappa+O(A)\) on \([-A,A]\). It
also separates our examples for small \(A\), including when their
separation is much smaller than \(A^2\). This follows by differentiating
\(-6a(1+af)^{-3}\Delta f\) before taking the difference.

\section{Field equation, common potential and
flux}\label{field-equation-common-potential-and-flux}

Take minimal coupling with a real scalar endomorphism \(U(x)\),

\[
(\Box_g-\mu_j-U)\phi_j=0.
\tag{2}
\]

The same real, static function \(U\) occurs in (2) for \(j=1,2\). Its
coefficient in the field equation is independent of mass, frequency and
the state parameter \(a\). An interaction through \((m_j+U)^2\) or a
time component of a vector potential would have mass- or
frequency-dependent terms and would define a different forward map.

In four spacetime dimensions \(\sqrt{|\det g|}=\Omega^4\) and
\(g^{\mu\nu}=\Omega^{-2}\eta^{\mu\nu}\). With flat contractions and
\(\psi_j=\Omega\phi_j\),

\[
\begin{aligned}
\Box_g\phi&=\Omega^{-4}\partial_\mu(\Omega^2\partial^\mu\phi),\\
\Omega^2\partial^\mu(\Omega^{-1}\psi)&=\Omega\partial^\mu\psi-\psi\partial^\mu\Omega,\\
\Omega^3\Box_g(\Omega^{-1}\psi)&=\Box_\eta\psi-\Omega^{-1}(\Delta\Omega)\psi,\\
0&=\big[\Box_\eta-\Omega^{-1}\Delta\Omega-\Omega^2(\mu_j+U)\big]\psi_j .
\end{aligned}
\tag{3}
\]

Substitute \(\psi_j=e^{-i\omega_j t}u_j\) and use
\(\omega_j^2-\mu_j=k^2\). Both equations use the same outgoing free
resolvent,

\[
\begin{aligned}
(-\Delta+V_j)u_j&=k^2u_j,\\
V_j&=P+\mu_j W,\qquad
P=\frac{a\Delta f}{1+af}+(1+af)^2U,\qquad
W=2af+a^2 f^2,\\
V_2-V_1&=dW .
\end{aligned}
\tag{4}
\]

In particular the common term is \(\Omega^2 U\) after reduction. We
impose the bound on \(U\) in (2). Even the one-channel choice
\(U=-\Omega^{-2}(\Omega^{-1}\Delta\Omega+\mu_j W)\) that sets \(V_j=0\)
depends on \(j\). Equality of both \textbf{potential functions} across
worlds would force equal positive \(\Omega\) by (4). Equality of the
sampled amplitudes is a weaker condition.

For the conserved Klein--Gordon current
\(j^\mu=\operatorname{Im}(\bar\phi g^{\mu\nu}\partial_\nu\phi)\),
reality of the coefficients gives \(\partial_\mu(\sqrt{|g|}j^\mu)=0\)
and reality of \(\Omega\) gives

\[
\sqrt{|g|}j^\mu=\operatorname{Im}(\bar\psi\partial^\mu\psi).
\tag{5}
\]

Use unit incident coefficient and the outgoing convention

\[
u_j(x)=e^{ip\cdot x}+\frac{e^{ik|x|}}{|x|}
           F_j(\widehat x,\theta)+O(|x|^{-2}).
\]

At infinity the incident density is \(\omega_j\) and the incident flux
magnitude is \(k\). The scattered radial flux per unit solid angle tends
to \(k|F_j|^2\). The ratio is \(|F_j|^2\). Unit incident flux rescales
both coefficients by \(k^{-1/2}\) and leaves their ratio unchanged. The
incident flux divided by the incident density equals the speed
\(k/\omega_j\). The record uses the complex outgoing-to-incident
coefficient with the known free propagation phase removed separately at
each \(\omega_j\). Intensities alone would lose phase.

For \(G(x)=e^{ik|x|}/(4\pi|x|)\) let \(Gv\) denote convolution. Since
\((-\Delta-k^2)G=\delta_0\), the sign and normalization of the data are

\[
\begin{aligned}
u&=e^{ip\cdot x}-G(Vu),\\
T(V)&=\int e^{it_*\cdot x}V(x)u(x)\,dx,\\
T_j&=T(V_j)=-4\pi F_j(\theta',\theta),\\
C&=(T_1+T_2)/2,\qquad D=(T_2-T_1)/(2d),\qquad T_{1,2}=C\mp dD .
\end{aligned}
\tag{6}
\]

The pair \((C,D)\) contains exactly the available data. Since \(U\) is
unknown, the candidate worlds can assign it different values. Each
candidate must satisfy both equations with its own single \(U\).
External knowledge fixing the same \(U\) across all competing hypotheses
would be a stronger prior.

\section{Independent caps and the first surviving mixed
term}\label{independent-caps-and-the-first-surviving-mixed-term}

For a quantitative result
without a common support radius take real bounded compactly supported
potentials with

\[
\|v\|_X=\max(\|v\|_\infty,\|v\|_1),\qquad
|a|\le A,\qquad \|U\|_X\le B.
\tag{7}
\]

The two radii are independent. The counterexamples of Section 5 can use
smooth potentials supported in any preassigned bounded open set
containing \(\operatorname{supp}f\). The rank proof also works on that
test space. Consequently exact nonuniqueness survives any positive bound
in an ordinary fixed \(C^s\) or Sobolev norm finite on these controls,
by shrinking the perturbation. A uniform upper bound under a different
norm requires its own operator estimates.

\subsection{Convergence and a divided
response}\label{convergence-and-a-divided-response}

Splitting at distance one gives \(\|Gv\|_\infty\le\gamma\|v\|_X\) with
\(\gamma=1/2+1/(4\pi)\). Products with an \(L^\infty\) function obey the
corresponding ideal bound in \(X\). On \(\|V\|_X\le Q\) with
\(\gamma Q<1\), the outgoing Neumann series converges. Its term of
degree \(n\) has absolute value at most \(\gamma^{n-1}\|V\|_X^n\).
Differentiating the multilinear series gives

\[
\|T^{(l)}(V)\|\le c_l=\frac{l!\,\gamma^{l-1}}{(1-\gamma Q)^{l+1}},
\qquad l\ge1 .
\tag{8}
\]

This follows by summing the \(l\)-th derivative of the scalar majorant
\(z/(1-\gamma z)\). Derivatives may be taken on the ambient
\(L^1\cap L^\infty\). The constructed perturbations remain compactly
supported.

Define \(\nu(s)=\mu_1+sd\) for \(0\le s\le1\) and \(h_a=f+af^2/2\). The
fundamental theorem of calculus along the segment between the two
effective potentials gives

\[
D=aZ(a,U),\qquad Z(a,U)=\int_0^1 T'(P+\nu(s) W)[h_a]\,ds,\qquad
\Phi(a,U)=(C(a,U),Z(a,U)).
\tag{9}
\]

The integral is a proof identity. It requests no extra mass or
measurement. \(Z\) is analytic near zero, including \(a=0\). It is an
auxiliary map for the construction, since the observer does not know
\(a\).

\subsection{Expansion}\label{expansion}

Set

\[
\begin{aligned}
w(x)&=e^{iq\cdot x},\qquad L(v)=\int wv\,dx,\qquad b=L(f),\\
\mathcal B(v,z)&=\iint e^{it_*\cdot x}v(x)G(x-y)z(y)e^{ip\cdot y}\,dy\,dx,\\
M(v)&=\mathcal B(f,v)+\mathcal B(v,f),\\
X_j&=\Delta f+2\mu_j f,\qquad \bar X=(X_1+X_2)/2 .
\end{aligned}
\tag{10}
\]

Here the bar on \(\bar X\) denotes the average. From (6),
\(T(V)=L(V)-\mathcal B(V,V)+O(\|V\|_X^3)\). In particular
\(T''(0)[f,v]=-M(v)\). With \(\tau=|a|+\|U\|_X\),

\[
V_j=U+aX_j+2afU+a^2(\mu_j f^2-f\Delta f)+O_X(\tau^3).
\]

Inserting this in (6), or differentiating (9), yields

\[
\begin{aligned}
C&=L(U)+aL(\bar X)+O(\tau^2),\\
Z&=b+a\beta-M(U)+O(\tau^2),\qquad
\beta=\tfrac12 L(f^2)-M(\bar X),\\
D&=ab+a^2\beta-aM(U)+O(|a|\tau^2).
\end{aligned}
\tag{11}
\]

In particular \(L(X_j)=(2\mu_j-|q|^2)b\), so differencing removes the
derivative term at first order. The common \(2afU\) term drops out of
the linear functional in the difference. The two orderings in \(-aM(U)\)
survive. All terms depending only on \(U\) cancel exactly because
\(D(0,U)=0\). The factor \(|a|\) in the remainder follows from (9), even
if \(B\) is much larger than \(A\). Section 4 proves that \(M\) can vary
arbitrarily in the complex plane on the real kernel of \(L\).

\section{The real rank-four lemma}\label{the-real-rank-four-lemma}

\textbf{Lemma.} For every \(f\) and pair allowed in Section 1, and every
bounded open \(O\supset\operatorname{supp}f\), the map

\[
v\longmapsto (L(v),-M(v))=D_U\Phi(0,0)v,\qquad
C_c^\infty(O,\mathbb R)\longrightarrow\mathbb C^2
\tag{12}
\]

is onto over \(\mathbb R\). There is no condition on \(b\).

\textbf{Proof.} Symmetry \(G(x-y)=G(y-x)\), with no conjugation, gives
\(M(v)=\int H v\,dx\) with

\[
H=e^{it_*\cdot x}G(fe^{ip\cdot x})+
  e^{ip\cdot x}G(fe^{it_*\cdot x}).
\tag{13}
\]

The kernel is smooth by convolution with smooth compact inputs. A real
linear dependence would give complex \(\alpha,\zeta\), not both zero,
with

\[
\alpha w+\bar\alpha\bar w+\zeta H+\bar\zeta\bar H=0\quad\text{on } O .
\tag{14}
\]

For \(v\in\{p,t_*,-p,-t_*\}\) put

\[
P_v=e^{iv\cdot x}(-\Delta-k^2)e^{-iv\cdot x}
    =-\Delta+2iv\cdot\nabla,\qquad
s_v(\xi)=|\xi|^2-2v\cdot\xi .
\]

These operators commute. Both \(P_p\) and \(P_{t_*}\) kill \(w\) since
\(p\cdot q=t_*\cdot q=|q|^2/2\). Applying \(P_{t_*}\) to the first
summand in (13) gives \(wf\). Applying \(P_p\) to the second gives the
same \(wf\). Thus

\[
P_pP_{t_*}H=(P_p+P_{t_*})(wf).
\]

Apply \(P_pP_{t_*}P_{-p}P_{-t_*}\) to (14). The plane waves disappear.
What remains is supported inside \(\operatorname{supp}f\subset O\), so
this new equality holds globally. For this proof alone use
\(\widehat f(\xi)=\int e^{-i\xi\cdot x}f(x)\,dx\). Reality of \(f\)
gives

\[
\begin{aligned}
0&=\zeta J_+(\xi)\widehat f(\xi-q)
   +\bar\zeta J_-(\xi)\widehat f(\xi+q),\\
J_+&=(s_p+s_{t_*})s_{-p}s_{-t_*},\qquad
J_-=(s_{-p}+s_{-t_*})s_p s_{t_*}.
\end{aligned}
\tag{15}
\]

Suppose \(\zeta\ne0\). Fix \(\xi_{\mathrm{base}}\) outside the countable
union of null sets where either polynomial vanishes at
\(\xi_n=\xi_{\mathrm{base}}+(2n+1)q\), \(n=0,1,\ldots\). They are
nonzero polynomials, also for \(p=t_*\). For all large \(n\),
\(p\cdot\xi_n\) and \(t_*\cdot\xi_n\) are positive and all four symbols
are positive. At these points

\[
\frac{J_+}{J_-}
=\frac{1/s_p+1/s_{t_*}}{1/s_{-p}+1/s_{-t_*}}>1 .
\]

By (15), \(|\widehat f(\xi_{\mathrm{base}}+2(n+1)q)|\) then equals this
ratio times \(|\widehat f(\xi_{\mathrm{base}}+2nq)|\). Decay at infinity
forces a zero tail. Iterating backwards gives
\(\widehat f(\xi_{\mathrm{base}})=0\) almost everywhere, contrary to
\(f\ne0\). Hence \(\zeta=0\). Since \(q\ne0\), the real and imaginary
parts of \(w\) are independent on \(O\), so \(\alpha=0\) as well. This
proves (12). No Fourier values of an unknown potential were inferred
from data. \(\square\)

\textbf{Explicit real controls.} Let \(g_1,\dots,g_4\) be the entries of
\((\Re w,\Im w,-\Re H,-\Im H)\). Choose a nonnegative smooth cutoff
\(\vartheta\) supported in \(O\), positive on a neighborhood of
\(\operatorname{supp}f\). The real Gram matrix
\(J_{ij}=\int\vartheta g_i g_j\,dx\) is positive definite by the same
lemma on that neighborhood. In real coordinates
\(z=(\Re z_1,\Im z_1,\Re z_2,\Im z_2)\) define

\[
Rz=\vartheta\sum_{i=1}^4 g_i(J^{-1}z)_i,\qquad
(L,-M)R=I,\qquad N=\max(1,\|R\|).
\tag{16}
\]

Use the maximum of the two complex moduli for the output norm and the
\(X\) norm for controls. \(R\) produces a single real compactly
supported function. No unknown measurements enter its definition.

\section{Exact pairs inside the cap}\label{exact-pairs-inside-the-cap}

Choose \(0<r\le1\) small enough for (8) on \(|a|\le r\),
\(\|U\|_X\le r\), with \(r\|f\|_\infty<1/2\). Let \(K\ge1\) bound both
\(\|\Phi'\|\) and \(\|\Phi''\|\) there for the input norm
\(|\delta a|+\|\delta U\|_X\). Section 8 gives formulas using only known
quantities. Assume

\[
0<A,B\le r,\qquad KN(A+B)\le\tfrac12,\qquad
S=1+|b|+3Kr,\qquad c=\frac{1}{16NS}.
\tag{17}
\]

These are upper limits on the size of the neighborhood. They allow
arbitrarily different rates for \(A\) and \(B\).

\textbf{Theorem 1.} Start from any \(0<|a|\le A/2\), \(\|U\|_X\le B/4\).
There exists \(U'\) with \(\|U'-U\|_X\le B/4\) such that, with
\(a'=a(1+cB)\),

\[
T_j(a',U')=T_j(a,U)\quad (j=1,2),\qquad
|\mathcal K(a')-\mathcal K(a)|=\kappa c |a| B .
\tag{18}
\]

More generally, any \(a'=a(1+s)\) with \(|s|\le cB\) is possible and the
gap is \(\kappa|as|\).

\textbf{Proof and construction.} Take \(|s|\le cB\) and \(a'=a(1+s)\).
At \(a'\) the desired value of \(\Phi\) is

\[
Y=(C(a,U),Z(a,U)/(1+s)).
\]

This preserves \(aZ\) exactly. For \(|z|\le B/(4N)\) iterate from
\(z_0=0\) by

\[
z_{n+1}=z_n+Y-\Phi(a',U+Rz_n).
\tag{19}
\]

In this ball \(|a'|<A\) and \(\|U+Rz\|_X\le B/2\). By (12), (16) and the
bound on \(\Phi''\), the derivative of the iteration has norm at most
\(KN(A+B)\le1/2\). Since \(|s|<1/2\) and
\(|Z(a,U)|\le |b|+K(|a|+\|U\|_X)\), its value at zero has norm at most
\(|s|(K|a|+2|Z(a,U)|)\le 2cBS=B/(8N)\). The ball maps into itself. The
contraction limit gives \(U'=U+Rz_\infty\) and
\(\|U'-U-Rz_n\|_X\le 2^{-n}B/4\). This is an exact solution of the
outgoing equations. \(\square\)

\textbf{Why the ambiguity is open.} Strict inequalities on the initial
parameters give an open set in the relative state topology. For fixed
nonzero \(a\), the map from the four controls to \((C,D)\) has
derivative \(\operatorname{diag}(1,a)D_U\Phi\,R\), invertible by (17).
The transformation from \((C,D)\) to the two records is invertible for
\(d>0\). Both endpoint worlds therefore cover open neighborhoods of
their common record while retaining slack in the cap. Their intersection
is open in \(\mathbb C^2\). The control matrix determinant remains
nonzero under small changes of \(f\) in a fixed-support \(C^2\)
topology, \(k\), masses and directions. The same known profile is always
used on both sides of each comparison.

For a visible pair (\(b\ne0\)) under \(K(2A+B)<|b|\),
\(\Re(\bar b\,\partial_a D)/|b|\ge |b|-K(2A+B)>0\) at fixed \(U\) by
(9). Equal records at distinct values of \(a\) then require genuinely
different nuisance potentials.

\textbf{Geometric distinctness.} The two values in (18) have the same
sign. Even if the laboratory labels were forgotten, the metrics could
not be isometric. Along either ray \(a=\pm t\) with \(t>0\),

\[
\frac{d}{dt}|R_g(x)|=6|\Delta f(x)|\frac{1-2af(x)}{(1+af(x))^4}.
\]

This is positive wherever \(\Delta f\ne0\) under \(r\|f\|_\infty<1/2\).
Evaluating at a maximizer for the smaller \(t\) shows that the invariant
\(\sup |R_g|\) strictly increases. This check uses no extra measured
observable. The inference target remains (1).

\textbf{At a Fourier zero.} If \(b=0\), then \(\Phi(0,0)=0\). Set
\(a_*=\min(A/2,B/(8NK))>0\). In (19) take \(a'=a_*\), \(U=0\), \(Y=0\).
The initial residual has norm at most \(K a_*\le B/(8N)\). Thus a curved
world of potential norm at most \(B/4\) has \(T_1=T_2=0\), just as
\((0,0)\) does. For fixed directions, \(b=0\) imposes two independent
real linear conditions on the profile by independence of
\(\Re w,\Im w\). The open-set conclusion in (18) needs no such zero.

\textbf{A fully specified visible example.} In the chosen units use
\(k=1\), \((\mu_1,\mu_2)=(1,4)\), \(\theta=e_1\), \(\theta'=e_2\) and

\[
f(x)=
\begin{cases}
\exp[-1/(1-4|x|^2)] & |x|<1/2,\\
0 & |x|\ge1/2 .
\end{cases}
\]

Then \(\Re b\ge\cos(\sqrt2/2)\int f\,dx>0\). Use \(O=\{|x|<2\}\) and
\(\vartheta(x)=f(x/2)\) in (16). Take any \(A,B\) satisfying (17) and
\(2KA<|b|/2\), for instance \(A=\min(r/2,1/(8KN),|b|/(8K))\) and
\(B=\min(r/2,1/(8KN))\). Start at \((A/3,B f/(8\|f\|_X))\). Equations
(16) and (19) define the other potential by a convergent series of four
real controls. The curvature gap is exactly \(\kappa c AB/3\). This
example has nonzero linear sensitivity and uses no symmetry of the
unknown potential.

\section{What the subtraction can
resolve}\label{what-the-subtraction-can-resolve}

Use a deterministic complex error disk \(|\widetilde F_j-F_j|\le\sigma\)
in each channel. Define \(\epsilon=4\pi\sigma\) and \(E=\epsilon/d\).
Then \(|\widetilde T_j-T_j|\le\epsilon\), \(|\widetilde D-D|\le E\) and
\(|\widetilde C-C|\le\epsilon\). Errors in \(C,D\) are coupled. We keep
the original two disks when proving lower bounds. Residual phase errors
must be included in \(\sigma\). For example a phase error at most
\(\delta_j\) contributes at most \(|F_j|\delta_j\) to the complex error.
A momentum mismatch is outside the assumed protocol.

Let \(\mathcal R_a\) be the infimum over estimators of the worst
absolute error in \(a\) over (7) and the two disks. Then
\(\mathcal R_{\mathcal K}=\kappa\mathcal R_a\). One exact representation
is

\[
\mathcal R_a
=\tfrac12\sup\{|a_+-a_-|:\ |T_{j,+}-T_{j,-}|\le 2\epsilon
                       \ \text{for }j=1,2\}.
\tag{20}
\]

The supremum ranges over admissible pairs of worlds. Two disks of equal
radius overlap exactly under these inequalities, and componentwise
midpoints give a common readout. Conversely, at each readout the
midpoint of the infimum and supremum of feasible \(a\) has error at most
half the feasible diameter. This also handles feasible sets with missing
endpoints.

Suppose \(b\ne0\) and \(2KA<|b|\). The known clean response
\(D_0(a)=aZ(a,0)\) satisfies

\[
|D_0'(a)-b|\le 2K A,\qquad
|D(a,U)-D_0(a)|\le K |a|B .
\]

Project onto the unit vector \(b/|b|\) with the real inner product
\(\langle z,v\rangle=\Re(\bar z v)\). The projected clean curve is
strictly increasing. Clip the projected observation to its range and
invert. By its minimum slope, and allowing also the constant zero
estimator,

\[
\boxed{\displaystyle
\frac{cAB}{4}\ \le\ \mathcal R_a\ \le\
\min\left\{ A,\frac{E+KAB}{|b|-2KA}\right\}.}
\tag{21}
\]

The lower bound uses (18) at \(a=A/2\). The upper bound needs only the
difference. Inverting the known nonlinear clean response avoids a
spurious \(A^2\) uncertainty when \(B\) is tiny. The actual local error
of the clipped inverse is bounded by \((E+K|a|B)/(|b|-2KA)\).

For an all-noise order bound, define \(K_T=K+d(|b|+2Kr)\). At \(U=0\),
each \(T_j\) has derivative bounded by \(K_T\). The two worlds
\(a=\pm\min(A,\epsilon/K_T)\), \(U=0\), pass (20). Combining with (21),
for fixed visible design and sufficiently small independent caps,

\[
\mathcal R_{\mathcal K}\asymp
\kappa\min\left\{ A,\ AB+\frac{4\pi\sigma}{d|b|}\right\}.
\tag{22}
\]

The constants in this order statement need not be uniform as \(d\) or
\(|b|\) tends to zero. With \(B=0\) and no noise the visible clean
response is locally invertible. With any fixed positive cap, (18) rules
out a modulus tending to zero with the data error alone, even using both
complex readings.

\textbf{Detection versus estimation.} If \(K(A+B)<|b|\), then
\(|D|\ge |a|(|b|-K(A+B))\). A flat world always gives \(D=0\) regardless
of its allowed potential. Thus \(|\widetilde D|>E\) certifies
nonflatness, and \(|a|(|b|-K(A+B))>2E\) guarantees that test will
succeed. Even at zero noise this test can certify nonflatness for both
worlds in (18) while leaving their curvature values unresolved.

\section{Sharp leading threshold with both
readings}\label{sharp-leading-threshold-with-both-readings}

Throughout this section assume \(b\ne0\). The noiseless coefficient depends on how much of the mixed response
remains after the common reading is enforced. Define for \(\lambda\ge0\)

\[
\rho(\lambda)=\sup\{s\ge0:\ \exists v\ \text{real, compactly supported},\
 \|v\|_X\le1,\ L(v)=0,\ |s b-M(v)|\le\lambda\}.
\tag{23}
\]

This uses only known linear kernels. The rank lemma implies
\(0<\rho(0)\le\rho(\lambda)\le(\|M\|+\lambda)/|b|\) for \(b\ne0\). In
fact a small multiple of \(R(0,-b)\) is feasible at zero noise. The
condition \(L(v)=0\) matters because the experiment keeps the common
reading too.

\textbf{Theorem 2.} For a fixed visible design, as \(A,B\downarrow0\)
independently, uniformly for \(0\le\lambda=E/(AB)\le\Lambda<\infty\),

\[
\boxed{\displaystyle
\mathcal R_{\mathcal K}
   =\kappa AB\,[\rho(\lambda)+O_\Lambda(A+B)] .}
\tag{24}
\]

In particular \(\kappa\rho(0)\) is the exact limiting factor multiplying
\(AB\) at zero noise. The same proof works with smooth compact
potentials throughout, with that restriction in (23). Further
restrictions on the feasible linear controls can change the coefficient.

\subsection{Upper bound}\label{upper-bound}

Write \(a_\pm=a_0\pm h\) with \(h\ge0\) and \(U_\pm=U_0\pm v\). Use
\(\Delta_* Y=(Y_+-Y_-)/2\) for a half-difference and \(u=A+B\). For a
pair in (20), \(|\Delta_* C|\le\epsilon\) and \(|\Delta_* D|\le E\).
From (21) and (20), \(h=O_\Lambda(AB)\). For any two capped worlds the
derivative estimates for \(\Phi\) give

\[
\begin{aligned}
\Delta_* C &= L(v)+O(h+u\|v\|_X),\\
\Delta_* D &= b h-a_0 M(v)+O\big(u(h+A\|v\|_X)\big).
\end{aligned}
\tag{25}
\]

Indeed, along the joining segment
\(\partial_a D=Z+a\partial_a Z=b+O(u)\) and \(D_U D=-aM+O(Au)\) in
operator norm. The mean of \(a\) on that segment is \(a_0\). This
controls differences of remainders even when one cap is extremely small.

Put \(s=h/(AB)\) and \(v_0=(a_0/A)v/B\). Then \(\|v_0\|_X\le1\),
\(L(v_0)=O_\Lambda(u)\) and \(|s b-M(v_0)|\le\lambda+O_\Lambda(u)\).
Project the last residual onto the closed disk of radius \(\lambda\),
calling the projected point \(z\). Adding

\[
R\big(-L(v_0),\,M(v_0)-s b+z\big)
\]

to \(v_0\) enforces \(L=0\) and residual \(z\) at cost \(O_\Lambda(u)\)
in norm, by (16). Divide the corrected control and \(s\) by the same
factor \(1+O_\Lambda(u)\ge1\) to fit the unit ball. Indeed, the second coordinate of (16) is \(-M\), so the corrected mixed term equals \(sb-z\). This proves
\(s\le\rho(\lambda)+O_\Lambda(u)\), including \(\lambda=0\).

\subsection{Attainment to leading order with exact nonlinear
constraints}\label{attainment-to-leading-order-with-exact-nonlinear-constraints}

Take any feasible \((s,v)\) in (23). First multiply both by \(1-L_0 u\)
where \(L_0\) is a fixed large constant and \(u\) is sufficiently small.
Denote the scaled pair again by \((s,v)\) and write \(z=s b-M(v)\),
\(|z|\le\lambda\). This leaves \(L_0 Bu\) slack for each potential.
Start with

\[
a_+=A,\quad a_-=A-2ABs,\qquad U_+=Bv,\quad U_-=-Bv .
\]

The geometric caps hold for small \(B\) since \(s\) is uniformly
bounded. Aim for the exact constraints

\[
C_+-C_-=0,\qquad D_+-D_-=2ABz .
\tag{26}
\]

The initial residual in the first constraint is \(O_\Lambda(Bu)\) by
(25). In the second it is \(O_\Lambda(ABu)\), using \(a_0=A-ABs\).
Divide the second constraint by \(A\). Since \(a_+=A\), changing \(U_+\)
alone now changes the left sides exactly through \(\Phi(A,U_+)\). The
derivative on corrections \(R y\) is \(I+O(KNu)\).

More explicitly, for the target \(Y=(C_-,D_-/A+2Bz)\) the initial
distance \(\|Y-\Phi(A,Bv)\|\) is at most \(C_\Lambda Bu\), with
\(C_\Lambda\) independent of the chosen feasible pair and \(L_0\).
Iterate (19) at \(A,Bv\) on \(|y|\le2C_\Lambda Bu\). Taking
\(L_0>2NC_\Lambda\) keeps the whole ball inside the physical cap. The
derivative bound in (17) gives convergence and (26) holds exactly at the
limit. For the original two channels the resulting gaps are
\(\mp2dABz\), each of modulus at most \(2\epsilon\). Thus (20) gives the
scaled \(s AB\) as a lower bound. Undoing the factor \(1-L_0u\) in the
supremum costs only \(O_\Lambda(u)\) in the coefficient. This proves
(24). \(\square\)

\subsection{Evaluating the coefficient without scattering
data}\label{evaluating-the-coefficient-without-scattering-data}

A finite-dimensional dual formula is available. For real \(g\) let
\(\|g\|_*=\sup_{\|v\|_X\le1}|\int gv\,dx|\) on the same compact real
controls. Then

\[
\rho(\lambda)=
\inf_{\substack{\zeta,\alpha\in\mathbb C\\ \Re(\bar\zeta b)=1}}
\left\{\lambda|\zeta|+
 \left\|\Re\big(\bar\zeta H+\bar\alpha w\big)\right\|_*\right\}.
\tag{27}
\]

To see this, take the closure in \(\mathbb C\) of the image under \(M\)
of the unit ball in \(\ker L\), then add the closed noise disk. This is
a bounded symmetric convex set containing a neighborhood of zero by
(12). Closure leaves the radial supremum unchanged. An approximating
preimage can be corrected by (16) with vanishing cost and then rescaled,
as in the upper bound. Supporting lines with normal \(\zeta\) normalized
against \(b\) give its radius along \(b\). The norm of the restriction
to \(\ker L\) is the least extension norm by real Hahn--Banach. The
difference of any two extensions factors through \(L\), producing the
free multiplier \(\alpha\).

For (7), \(\|g\|_*\) is the supremum of \(\int_S |g|\,dx\) over bounded
measurable sets \(S\) of volume at most one. Indeed one may match the
sign of \(g\) and allocate the unit \(L^1\) budget to its largest
absolute values under the pointwise cap one. On any bounded domain this
follows by filling the superlevel set down to the threshold volume,
splitting a level set if necessary. Exhaust by bounded domains. Smooth
compact approximations give the same supremum for the bounded continuous
kernels here. Equations (23) and (27) specify a design-dependent number
using only the forward design.

\subsection{If only the difference is
retained}\label{if-only-the-difference-is-retained}

For the estimator restricted to \(\widetilde D\), (24) holds with
\(\rho_D\) defined by deleting the constraint \(L(v)=0\) from (23). In
(27) this means setting \(\alpha=0\). Indeed the exact error set for
\(D\) is the disk of radius \(E\) since opposite channel errors can
realize any point of that disk. The upper proof drops the equation for
\(C\) and uses \(R(0,M(v_0)-sb+z)\) for the residual correction. The
lower proof imposes only the second constraint of (26). At \(a_+=A\),
one corrects \(Z\) by the two real controls \(R(0,y)\) since
\(D_U Z(0,0)R(0,y)=y\). The same slack and contraction bounds apply.
Thus \(\rho_D\ge\rho>0\). Keeping both readings cannot remove the
leading ambiguity.

\section{Explicit constants for the cap
checks}\label{explicit-constants-for-the-cap-checks}

The following conservative recipe makes (17) and the error bounds
checkable. Write \(F=\|f\|_\infty\), \(F_X=\|f\|_X\),
\(D_f=\|\Delta f\|_X\), \(J_f=\|f^2\|_X/2\) and \(H_r=F_X+rJ_f\). Choose
\(r\le1\) with \(rF<1/2\) and \(\gamma Q<1/2\), where

\[
Q=\frac{rD_f}{1-rF}+(1+rF)^2r+\mu_2r(2+rF)F_X .
\]

Such a choice always exists. One may halve from one, checking \(rF<1/2\)
before evaluating \(Q\). The bound applies to all \(P+\nu(s)W\) in (9).
For the first and second derivatives of these potentials in \((a,U)\)
use

\[
\begin{aligned}
P_1&=\frac{D_f}{(1-rF)^2}
      +2(1+rF)(\mu_2 F_X+rF)+(1+rF)^2,\\
P_2&=\frac{2F D_f}{(1-rF)^3}
      +2\mu_2 F F_X+2rF^2+4(1+rF)F .
\end{aligned}
\]

Indeed the derivative in \(a\) of \(a\Delta f/(1+af)\) is
\(\Delta f/(1+af)^2\) and the mixed derivative in directions \(1,v\) of
\((1+af)^2 U\) is \(2(1+af)fv\). The second derivative in \(U\)
vanishes. Combine (8) and (9) by the chain rule. A valid bound is the
maximum of the five entries

\[
K=\max\left\{
1,\ c_1P_1,\ c_2P_1^2+c_1P_2,\
c_2P_1 H_r+c_1 J_f,\
(c_3P_1^2+c_2P_2)H_r+2c_2P_1 J_f
\right\}.
\tag{28}
\]

In particular each remainder in the first-order expansions of \(C\) and
\(Z\) in (11) is bounded by \(K\tau^2/2\). The same bound multiplied by
\(|a|\) holds for \(D\). No unknown constant is needed to set up the
contraction test (17). For a larger allowed prior ball, the local exact
counterexamples remain admissible by choosing smaller interior radii.
The quantitative upper bounds apply on the stated small class.

\textbf{Additional check on the dynamics.} Even if one mass vanishes,
the smallness choice excludes a negative spatial mode. The
time-dependent reduced spatial operator is \(-\Delta+P+\mu_j\Omega^2\).
The Schur test with weight \(|P|^{1/2}\) on its nonzero set gives
\(\||P|^{1/2}(-\Delta)^{-1}|P|^{1/2}\|_{2\to2}\le\gamma\|P\|_X<1\) from
the same kernel split. Equivalently
\(\int |P||v|^2\le\gamma\|P\|_X\int|\nabla v|^2\) by factoring through
\((-\Delta)^{-1/2}\) and duality. The remaining \(\mu_j\Omega^2\) is
nonnegative. The ambiguity does not require a resonance or an unstable
background.

\section{Related work and scope}\label{related-work-and-scope}

Liimatainen and Oksanen {[}1, Eq. 8 and Prop. 2.1{]} give the closely
related conformal wave-operator identity. Stefanov and Yang {[}2, Sec.
2.2{]} analyze gauge freedom for Lorentzian boundary data; the forward
reduction here is derived separately for minimal scalar coupling.
Bonnet-Ben Dhia, Chesnel and Nazarov {[}3, Sec. 4{]} use
finite-direction real controls and a nonlinear correction in acoustic
scattering. Here the divided two-mass response is essential: the
undivided potential derivatives at the common free background agree.
Novikov {[}4, Sec. 1{]} treats the complete
incident and outgoing fixed-energy shell; two mass readings at one angular pair cannot be
substituted for those data.

The conclusions concern a fixed static profile, one ordered angular
pair, and phase-calibrated complex measurements. They do not cover extra
angular pairs, continuum data, unknown phase, intensity-only data, an
externally known potential, or actual experimental sensitivity. The
literature comparison is not a priority claim.

\section*{Funding}
This research received no external funding.

\section*{Data Availability}
All arguments are contained in the article. No datasets were used.

\section*{AI Assistance}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\section*{Conflicts of Interest}
The author declares no conflicts of interest.

\section{References}\label{references}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  T. Liimatainen and L. Oksanen (2022), Counterexamples to inverse
  problems for the wave equation, \emph{Inverse Problems and Imaging}
  16, 467--479. \href{https://doi.org/10.3934/ipi.2021058}{DOI}.
\item
  P. Stefanov and Y. Yang (2018), The inverse problem for the
  Dirichlet-to-Neumann map on Lorentzian manifolds, \emph{Analysis \&
  PDE} 11, 1381--1414.
  \href{https://doi.org/10.2140/apde.2018.11.1381}{DOI}.
\item
  A.-S. Bonnet-Ben Dhia, L. Chesnel and S. A. Nazarov (2015),
  Non-scattering wavenumbers and far field invisibility for a finite set
  of incident/scattering directions, \emph{Inverse Problems} 31, 045006.
  \href{https://doi.org/10.1088/0266-5611/31/4/045006}{DOI}.
\item
  R. G. Novikov (2005), The \(\bar\partial\)-approach to approximate
  inverse scattering at fixed energy in three dimensions,
  \emph{International Mathematics Research Papers}, 287--349.
  \href{https://doi.org/10.1155/IMRP.2005.287}{DOI}.
\end{enumerate}

\end{document}